\documentclass[11pt,a4paper]{article}
\usepackage[left=26mm,right=26mm,top=25mm,bottom=26mm,headheight=15pt,headsep=10pt]{geometry}
\usepackage{amsmath,amsthm,amssymb,booktabs,microtype,graphicx,xcolor,tikz}
\definecolor{accent}{RGB}{18,73,102}
\usepackage[colorlinks=true,allcolors=accent,pdfauthor={Pinwheel project},pdfsubject={AI-generated mathematics. Initiated and curated by Nikita Evgenyevich Marsakov. Open for independent verification.},pdftitle={Pointedness can decrease the number of pseudotriangulations}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\Cat}{\mathrm{Cat}}
\newcommand{\NT}{N(\varnothing)}
\newcommand{\NP}{N(\{O\})}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries Pointedness can decrease the number\\[3pt] of pseudotriangulations\par}
\vspace{8pt}
{\small Project initiated and curated by \textbf{Nikita Evgenyevich Marsakov}\par}
\vspace{4pt}
{\small AI-generated research note \quad$\cdot$\quad Open for review \quad$\cdot$\quad 30 December 2026\par}
{\small\href{https://github.com/nemarsakov/pinwheel-pseudotriangulations}{Source code, verification records and discussion on GitHub}}
\end{center}
\begin{abstract}
Aichholzer, Orden, Santos and Speckmann conjectured that the number of pseudotriangulations with a prescribed set of pointed interior vertices is monotone under inclusion of that set. A set of 85 integer points gives a counterexample when the centre alone is prescribed to be pointed among the interior vertices. Three paths of unavoidable edges separate the triangulation count into independent polygon counts. An edge whose deletion makes the centre pointed corresponds to an arm supplying just one neighbor. A ballot-number formula gives a strict reversal. For a sequence of larger configurations, the ratio approaches one half from above.
\end{abstract}

\section{The conjecture and a counterexample}

Let $A$ be a finite point set in the plane with no three points collinear. A pseudotriangulation is a straight-line subdivision of its convex hull using exactly the vertices of $A$, each bounded face being a simple polygon with exactly three convex angles. A vertex is \emph{pointed} if one of its incident angles is greater than $\pi$. Hull vertices are always pointed by their exterior angle. For a subset $W$ of the interior vertices, write $N(W)$ for the number of pseudotriangulations whose pointed interior vertices are \emph{exactly} $W$. We count labelled geometric edge sets.

Conjecture~1 of Aichholzer et al.~\cite{aoss}, also Conjecture~3.10 of Rote et al.~\cite{rss}, asks whether $N(W\cup\{p\})\ge N(W)$ for every interior vertex $p\notin W$. The conjecture fails already at the first step from ordinary triangulations.

\begin{theorem}\label{thm:main}
Let $O=(0,0)$, let $R(x,y)=(-y,x-y)$, and set
\[
 A_i=(1000(60+i),-12000-i^2),\qquad B_i=R(A_i),\qquad C_i=R^2(A_i).
\]
Take the union of $\{O\}$ and the arms $A_1,\dots,A_{59}$, $B_1,\dots,B_{19}$, $C_1,\dots,C_6$. This set is in general position, $O$ is interior, and
\[
\boxed{\displaystyle\frac{\NP}{\NT}
=\frac{67762810778493654066711}{67763058498617014127110}<1.}
\]
\end{theorem}

The weaker question of comparing $\NT$ with $N(I)$ for the entire set $I$ of interior vertices remains separate. In particular, Theorem~\ref{thm:main} gives no counterexample to that comparison.

\paragraph{Strategy.}
The operations of inserting and deleting an edge are standard in pseudotriangulations~\cite{bss,rss}. Here the key statistic is the number of edges separable at a \emph{fixed} vertex, in the terminology of~\cite{ssw}. We count its mean over all ordinary triangulations. The three arms have deliberately unequal lengths, making that mean slightly less than one.

\newpage
\section{Three paths that every triangulation contains}

Allow any lengths $a,b,c$ from 1 to 59 for the moment. Let $(X,Y,Z)$ denote any cyclic ordering of $(A,B,C)$ with corresponding lengths $(m,n,r)$. For points $U,V,W$, write $[U,V,W]=\det(V-U,W-U)$.

\begin{lemma}\label{lem:order}
For indices on the indicated arms, the following are the signs of the determinants. Indices within each arm are in increasing order.
\[
\begin{array}{lll}
[O,X_i,X_j]>0 & [O,X_i,Y_j]>0 & [X_i,X_j,X_k]<0\\
{}[X_i,X_j,Y_k]>0 & [X_i,X_j,Z_k]<0 & [X_i,Y_j,Z_k]>0.
\end{array}
\]
Here $i<j$ in the first, fourth and fifth tests, and $i<j<k$ in the third.
\end{lemma}

\begin{proof}
Since $\det R=1$ and $R^3$ is the identity, take $X=A$. Put $x_i=1000(60+i)$ and $d_i=12000+i^2$. The first three determinants are
\[
\begin{split}
&1000(j-i)\bigl(12000-60(i+j)-ij\bigr),\\
&x_i(x_j+d_j)+d_i d_j,\qquad -1000(j-i)(k-i)(k-j).
\end{split}
\]
The parenthesis in the first line is at least $1439$. The fourth and fifth determinants divided by $j-i$ are respectively
\[
\begin{aligned}
 &1000(x_k+d_k+d_i)+(i+j)(d_k-x_i),\\
 &1000(d_i-x_k)-(i+j)(x_k+d_k+x_i).
\end{aligned}
\]
Use $61000\le x_k\le119000$, $d_i\le15481$ and $i+j\le118$. The last determinant in the lemma is the sum of three positive determinants based at $O$.
\end{proof}

These tests exhaust the triples. Every point other than $X_m,Y_n$ is strictly to the left of $X_mY_n$. Thus the hull is $A_aB_bC_c$. More generally, the triangle of any three representatives, one from each arm, contains $O$ strictly.

\begin{center}
\resizebox{.96\linewidth}{!}{%
\input{figure.tex}}
\par\smallskip
\begin{minipage}{.96\linewidth}\small
\textbf{Figure 1.} (a) The example after the orientation-preserving linear map $(x,y)\mapsto(x-y/2,\sqrt3\,y/2)$. The dots on the long arm are closely spaced. (b) A schematic sector of lengths 5 and 4 having the same sign rules. The shaded central triangle on $OY_1$ selects $X_3$, fixing the blue fan and leaving a polygon on the green side.
\end{minipage}
\end{center}

\newpage
\begin{lemma}\label{lem:paths}
All edges of each path $O,X_1,\ldots,X_m$ occur in every ordinary triangulation. The three resulting sectors can be triangulated independently.
\end{lemma}
\begin{proof}
An edge no segment on the point set can cross is unavoidable in a triangulation, by maximality. Such chains are useful separators in triangulation counting~\cite{rw}. Here the assertion follows directly from Lemma~\ref{lem:order}.

First consider $OX_1$. An edge within a single arm has its endpoints on the same side of this line, unless it shares an endpoint with $OX_1$. For an edge joining two different arms and disjoint in endpoints from $OX_1$, the points $O$ and $X_1$ lie on the same side of the line of that edge. Indeed, the three oriented possibilities are $X_jY_k$, $Y_jZ_k$ and $Z_jX_k$, and in each case both points are on the left.

Next consider $X_iX_{i+1}$. Its open left side contains $O$ and the $Y$ arm. Its open right side contains the $Z$ arm and all remaining $X$ vertices. A segment from $O$ to a right-side vertex has $X_i$ and $X_{i+1}$ on the same side of its line, by consecutiveness and the signs at $O$. A segment from $Y$ to $Z$ has both on the left. For a segment $Y_jX_k$ with $k\ne i,i+1$ the two signs coincide since $k<i$ or $k>i+1$. This exhausts potential crossings.

The paths meet only at $O$. Their union with the three hull edges divides the hull into the three simple polygons
\[
 D_{m,n}=(O,X_1,\ldots,X_m,Y_n,\ldots,Y_1)
\]
in counterclockwise order. In fact, consecutive paths and the hull edge joining their tips bound a face, with the third path leaving $O$ on the other side. Every input vertex is on this graph. Restriction and union therefore give inverse maps between triangulations of the entire set and triples of triangulations of these polygons.
\end{proof}

\section{Counting a sector}

We use the following elementary form of the polygon recurrence to avoid assumptions about visibility. A rooted subdivision of an abstract cyclic interval $q_i,\ldots,q_j$ is a single edge when $j=i+1$. Otherwise one chooses a third vertex $q_k$ with $i<k<j$ and two subdivisions on $[i,k]$ and $[k,j]$. The root triangle is $(q_i,q_k,q_j)$. Retain only subdivisions in which every triangle has positive orientation.

\begin{lemma}\label{lem:trees}
For a simple counterclockwise polygon in general position these subdivisions are in bijection with its geometric triangulations.
\end{lemma}
\begin{proof}
A triangulation gives a unique recursive subdivision by reading the triangle incident to the closing edge. Conversely the oriented triangle boundaries in a subdivision sum to the oriented polygon boundary, since each internal edge occurs twice in opposite directions. At every point off the edges the sum of the winding numbers of the triangles is thus the winding number of the polygon. Each triangle contributes either zero or one by positivity. The interiors are consequently disjoint, with multiplicity one inside the polygon and zero outside. Taking closures gives the required covering. A proper crossing would force overlapping triangle interiors, and general position excludes partial collinear overlaps. This gives the inverse.
\end{proof}

\newpage
Number the sector vertices $q_0,\ldots,q_{m+n}$ starting at $O$ and continuing along the displayed boundary. For $i<k<j$, Lemma~\ref{lem:order} gives the entire orientation test
\begin{equation}\label{eq:sign}
 [q_i,q_k,q_j]>0
 \quad\Longleftrightarrow\quad
 \begin{cases}
 k\le m,& i=0,\\
 j>m,& i>0.
 \end{cases}
\end{equation}
In particular a nontrivial polygon using only $X$ vertices admits no positive subdivision. An interval contained in $X_m,Y_n,\ldots,Y_1$ has only positive triangles. Its count with $v+2$ vertices is the Catalan number $\Cat_v$, with $\Cat_0=1$ for an edge.

Let $H(u,v)$ count the subdivisions on an interval consisting of the final $u+1$ vertices of $X$ followed by the first $v+1$ vertices of the reversed $Y$ list. Then
\begin{align}
 H(0,v)&=\Cat_v,\nonumber\\
 H(u+1,v)&=H(u,v)+\sum_{i=0}^{v-1}\Cat_i H(u+1,v-1-i).
 \label{eq:H}
\end{align}
Indeed the third vertex at the closing bridge is either the next $X$ vertex or a $Y$ vertex. Skipping even one $X$ vertex on the first choice would leave an impossible $X$ interval. In the second choice the separated $Y$ interval has $i+2$ vertices, giving the indicated Catalan factor.

Writing $C(z)=\sum_{v\ge0}\Cat_v z^v$, the relation $C=1+zC^2$ gives $1/(1-zC)=C$. Equation~\eqref{eq:H} now gives $\sum_v H(u,v)z^v=C(z)^{u+1}$ by induction. In particular,
\begin{equation}\label{eq:ballot}
 H(u,v)=\frac{u+1}{u+v+1}\binom{u+2v}{v}.
\end{equation}
For completeness, the coefficients of $C^{u+1}$ satisfy $H(u,0)=1$, $H(0,v+1)=H(1,v)$ and $H(u+1,v+1)=H(u,v+1)+H(u+2,v)$, by $C=1+zC^2$. Direct substitution of the factorials in~\eqref{eq:ballot} verifies all three identities, which determine the array row by row in $v$ and then in increasing $u$.

\begin{lemma}\label{lem:sector}
Let $T(m,n)$ be the total number of triangulations of $D_{m,n}$ and $S(m,n)$ the number in which $X_1$ is the only neighbor of $O$ on arm $X$. Then
\[
 T(m,n)=\sum_{u=0}^{m-1} H(u,n-1),\qquad S(m,n)=H(m-1,n-1).
\]
\end{lemma}
\begin{proof}
Root at $OY_1$. Equation~\eqref{eq:sign} allows precisely the choices $X_k$ for the third vertex, $1\le k\le m$. The left subproblem $O,X_1,\ldots,X_k$ has just the fan from $O$, because skipping a vertex would create an impossible $X$ interval. The right subproblem contributes $H(m-k,n-1)$ and does not involve $O$. Thus the $X$ neighbors are exactly $X_1,\ldots,X_k$, and the only $Y$ neighbor in this sector is $Y_1$. The singleton choice is exactly $k=1$.
\end{proof}

\newpage
\section{The role of a single pointed vertex}

\begin{lemma}\label{lem:erase}
Pseudotriangulations counted by $\NP$ correspond bijectively to pairs consisting of an ordinary triangulation and a choice of an arm on which $O$ has exactly one neighbor.
\end{lemma}
\begin{proof}
A pseudotriangulation counted by $\NP$ has exactly one reflex angle among the bounded faces. No hull vertex can supply such an angle, and at $O$ at most one angle exceeds $\pi$. Each face has three convex angles, so there is a single concave quadrilateral with reflex vertex $O$, and all other faces are triangles. The quadrilateral has a unique interior diagonal, joining $O$ to its opposite vertex. Inserting it gives a triangulation with a distinguished edge incident to $O$.

Conversely, removing an edge incident to $O$ from a triangulation merges its two incident triangles. The vertices opposite the edge are distinct and lie on opposite sides of its line. The union is a simple quadrilateral. If the removal makes $O$ pointed, the quadrilateral has its unique reflex angle at $O$ and is a pseudotriangle. This operation is inverse to the insertion above. The uniqueness of the diagonal excludes double counting, including when one triangulation permits several deletions.

It remains to characterize the allowable deletions. All three arms supply neighbors by Lemma~\ref{lem:paths}. If all three still do so after deletion, any one remaining neighbor from each arm forms a triangle strictly containing $O$. Hence the remaining rays cannot lie in an open half-plane through $O$. If one arm loses its sole neighbor, the other two arms lie strictly in a common open half-plane. For example, if $A$ is lost then $y-x>0$ on every $B_i$ and $C_i$. Cyclic symmetry handles the other two cases. The half-plane condition is precisely pointedness, proving the assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
A pseudotriangulation with no pointed interior vertex has only triangular faces. Write $(T_1,T_2,T_3)$ for the three totals in cyclic order and $(S_1,S_2,S_3)$ for the corresponding singleton counts. By Lemma~\ref{lem:sector}, all choices of extra neighbors on an arm are controlled by its outgoing sector alone. Lemmas~\ref{lem:paths} and~\ref{lem:erase} therefore give
\[
\NT=T_1T_2T_3,\qquad
\NP=S_1T_2T_3+T_1S_2T_3+T_1T_2S_3.
\]
The exact sector counts from~\eqref{eq:ballot} are shown below.
\begin{center}
\small
\begin{tabular}{@{}crr@{}}
\toprule
$(m,n)$ & $T(m,n)$ & $S(m,n)$\\
\midrule
$(59,19)$&33924757188891684030&6901933359022167843\\
$(19,6)$&356307&77805\\
$(6,59)$&28162853748509077265321588473588605&16283283462344039436550793302935885\\
\bottomrule
\end{tabular}
\end{center}
Thus $\NP/\NT=\sum_{i=1}^3 S_i/T_i$ is the fraction stated in the theorem. The denominator exceeds the numerator by $247720123360060399$ after reduction.\end{proof}

\newpage
\section{An infinite family}

The gap in Theorem~\ref{thm:main} is small. A choice of arm lengths at three different scales gives a larger gap.

\begin{theorem}\label{thm:limit}
Let $a,b,c$ be arbitrary positive integers, $M=\max(a,b,c)$ and
\[
 A_i=(20M(M+i),-5M^2-i^2),\qquad B_i=R(A_i),\qquad C_i=R^2(A_i).
\]
Keep $O$ and the three arms of lengths $a,b,c$ as before. The infimum of $\rho(a,b,c)=\NP/\NT$ over this family is $1/2$. More precisely, for every integer $t\ge2$,
\[
 \frac12 < \rho(t^3,t^2,t)\le \frac12+\frac3t.
\]
In particular, every $t\ge7$ gives a counterexample.
\end{theorem}

\begin{proof}
The signs of Lemma~\ref{lem:order} persist. In its proof replace $1000,60,12000$ by $20M,M,5M^2$, respectively. The first parenthesis is at least $2M^2$. Now $20M^2\le x_i\le40M^2$ and $5M^2\le d_i\le6M^2$. Thus the fourth determinant divided by $j-i$ is at least $400M^3-80M^3>0$, and the fifth is negative since $d_i<x_k$. The rest of the argument through Lemma~\ref{lem:erase} depends only on these signs and the separating half-planes, which also persist.

For a sector put $v=n-1$ and $D=\binom{m+2v}{v}$. The identities following~\eqref{eq:ballot} telescope to $T(m,n)=\Cat_v+H(m-2,v+1)$ for $m\ge2$. By~\eqref{eq:ballot},
\[
 S(m,n)=\frac{mD}{m+2v},\qquad T(m,n)=\Cat_v+\frac{(m-1)D}{n}.
\]
These formulas also hold for $m=1$ by direct substitution. Since $0<n\Cat_v=\binom{2v}{v}\le D$, we obtain
\begin{equation}\label{eq:bounds}
 \frac{n}{m+2n-2}\le \frac{S(m,n)}{T(m,n)}
 \le \frac{mn}{(m-1)(m+2n-2)},
\end{equation}
where only the upper bound requires $m\ge2$. Each lower bound exceeds $n/(2(a+b+c))$. The cyclic sum is therefore strictly greater than $1/2$.

For $m,n\ge2$ we have $(m-1)(m+2n-2)-m^2=(2n-3)(m-1)-1\ge0$. The first two sectors of $(t^3,t^2,t)$ thus contribute at most $1/t$ each. For the last sector,~\eqref{eq:bounds} gives at most $t/(2(t-1))\le1/2+1/t$. This proves the stated estimate and hence the infimum.
\end{proof}

This bound concerns only this family and the comparison at $O$. No lower bound of $1/2$ for general configurations is asserted.

\newpage
\section{Reproducibility and scope}

The reversal is easy to miss after rounding. This short Python certificate computes the exact ratio without generating individual triangulations.
\begin{quote}\footnotesize
\begin{verbatim}
from math import comb, prod
from fractions import Fraction

def sector(m, n):
    v = n - 1
    def H(u):
        a, b = divmod((u+1)*comb(u+2*v, v), u+v+1)
        assert b == 0
        return a
    return sum(H(u) for u in range(m)), H(m-1)

data = [sector(m,n) for m,n in [(59,19), (19,6), (6,59)]]
T = prod(t for t,s in data)
ratio = sum(Fraction(s,t) for t,s in data)
assert ratio < 1 and (T*ratio).denominator == 1
print(T, T*ratio, ratio)
\end{verbatim}
\end{quote}

The supplement also counts subdivisions by direct determinant tests on all interval triples, without the formula for $H$. For this check it counts pairs of triangles on the two sides of each candidate spoke and tests whether their merger is reflex at $O$. A separate implementation roots the recurrence at the hull edge.

\paragraph{Formal verification of Theorem~\ref{thm:main}.}
There are two ways to identify the objects being counted. By Theorem~2.6 of~\cite{rss} one can use maximal noncrossing graphs with the prescribed pointed vertices. Alternatively, one can specify the faces geometrically. For our two choices of $W$ the latter description requires only triangles and, when $W=\{O\}$, a single quadrilateral with a reflex corner at $O$. Indeed, each bounded face has three convex corners and its other corners are reflex. Each pointed interior vertex supplies exactly one reflex corner, and hull vertices supply none to bounded faces.

The accompanying Lean~4 project works directly with edge sets on the given points in $\mathbb R^2$. Each undirected segment has a fixed endpoint order. The graph definition tests intersections of open segments, tests pointedness by strict half-planes, and quantifies over all admissible supersets. It imposes no edge count or decomposition. A separate angular test uses the sign of the determinant of consecutive rays to recognize a gap greater than $\pi$.

\newpage
The face definition requires coverage of the closed hull, disjoint interiors and incidence on the inward sides of edges. These conditions are proved for the constructed subdivisions, including points on edges and vertices. The verification also checks that all 85 points are used. For the quadrilateral it verifies simplicity, the interior diagonal, the union of the two closed triangles and the uniqueness of refinement. Conversely, it recovers the sector data from a maximal graph. This gives equality of the two classes of edge sets in each case, before taking cardinalities.

\paragraph{Where to start.}
In the namespace \texttt{Pinwheel.Plane}, \texttt{both\_criteria} establishes the equivalences, \texttt{tile\_counts} gives the two exact integers, and \texttt{conclusion} gives the strict inequality and the ratio by cross multiplication. The statements \texttt{real\_counterexample} and \texttt{hull\_test} certify general position and interiority. Face witnesses are propositions and contribute no multiplicity. In \texttt{Monotonicity.lean}, \texttt{Pinwheel.Question.refutation} disproves the inclusion property even restricted to arbitrary finite point sets with triangular hulls.

\paragraph{Infinite family.}
The scalable construction has its own formal proof. In the namespace \texttt{Scaled.Plane}, \texttt{real\_configuration} and \texttt{hull\_test} together give the point count, general position, strict interiority of the centre and both counting identities. The equivalence \texttt{both\_criteria} applies to every positive triple of arm lengths. The statement \texttt{tiling\_family} gives the greatest lower bound, strict lower inequality, upper estimate and convergence for the ratio defined using closed faces. The statement \texttt{tiling\_reversal} gives a strict reversal for every integer $t\ge 7$. The two realizations use different coordinates. Theorem~\ref{thm:main} stands independently of Theorem~\ref{thm:limit}.

\paragraph{Provenance and review status.}
Nikita Evgenyevich Marsakov selected the question, commissioned repeated checks and curated the project for public release. He has not personally verified the mathematical arguments. OpenAI Codex searched the literature, discovered the construction, developed the proofs, wrote the Lean and Python code, generated the diagrams from coordinates, drafted this note and performed internal reviews. Independent scrutiny of the mathematical definitions, the proofs and the literature is invited. No external peer review or priority claim is implied.


\begin{thebibliography}{9}\footnotesize\setlength{\itemsep}{2pt}\setlength{\parskip}{0pt}
\bibitem{aoss} O. Aichholzer, D. Orden, F. Santos and B. Speckmann.
\href{https://doi.org/10.1016/j.jcta.2007.06.002}{On the number of pseudo-triangulations of certain point sets}.
\emph{J. Combin. Theory Ser. A} \textbf{115} (2008), 254--278.
\bibitem{bss} M. Ben-Ner, A. Schulz and A. Sheffer.
\href{https://doi.org/10.1016/j.comgeo.2012.11.002}{On numbers of pseudo-triangulations}.
\emph{Comput. Geom.} \textbf{46} (2013), 688--699.
\bibitem{rss} G. Rote, F. Santos and I. Streinu.
\href{https://arxiv.org/abs/math/0612672v2}{Pseudo-triangulations---a survey}.
arXiv:math/0612672v2, 2007.
\bibitem{rw} D. Rutschmann and M. Wettstein.
\href{https://arxiv.org/abs/2203.07584}{Chains, Koch chains, and point sets with many triangulations}.
arXiv:2203.07584, 2022.
\bibitem{ssw} M. Sharir, A. Sheffer and E. Welzl.
\href{https://doi.org/10.1016/j.jcta.2011.04.002}{On degrees in random triangulations of point sets}.
\emph{J. Combin. Theory Ser. A} \textbf{118} (2011), 1979--1999.
\end{thebibliography}
\end{document}